\documentclass[aps,pra,twocolumn,superscriptaddress,amsmath,amssymb,floatfix]{revtex4-2}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}

\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{bm}
\usepackage{amsthm}

\newtheorem{theorem}{Theorem}

\newcommand{\detD}{\det D}

\begin{document}

\title{Deterministic Rational-Matrix Lean 4 Certification of the Bowles--Quintino--Brunner Dimension Witness Across Six Superconducting Transmon Qubits and Three Processors}

\author{Robert Kadlec}
\affiliation{Masaryk University, Brno, Czech Republic}
\date{December 9, 2026}

\begin{abstract}
Prepare-and-measure dimension witnesses test whether observed input--output statistics exceed the capacity of bounded-dimension classical carriers without trusting internal gate calibrations. On superconducting transmons, weak anharmonicity allows leakage into the second excited state $|2\rangle$, turning the hardware into a three-level carrier where linear two-state ($d_C \le 2$) random-access-code inequalities cannot exclude a classical trit. Under the explicit assumption of independent preparation and measurement devices (no shared randomness), the nonlinear determinant witness of Bowles, Quintino, and Brunner (BQB) closes this loophole: any single common-factorization classical model with $d_C \le 3$ states yields a $3\times 3$ antipodal difference matrix $D$ of rank $\le 2$ and hence $\detD = 0$ identically, whereas $\detD \ne 0$ certifies $d_C \ge 4$ classical states (cubic $3\to 1$ QRAC target $|\detD| = 4/(3\sqrt{3}) \approx 0.7698$; algebraic maximum $1$).

We construct a self-contained, zero-Mathlib Lean~4.16.0 pipeline that machine-checks both linear QRAC classical ceilings and universal rational-matrix ($\forall K > 0$) interval-arithmetic proofs of $\detD \ne 0$ across explicit $L_\infty$ robustness balls centered directly on archived lossless integer counts. All $12$ reported experimental rows across six independent physical qubits and three superconducting processors are certified inside Lean~4 as Theorems~B6--B17 (with an automated multiline transitive \texttt{\#print axioms} audit confirming $160/160$ public declarations across the $8$-file repository suite, zero \texttt{sorryAx}, zero \texttt{ofReduceBool}, strictly standard axioms), paired with an explicit Trust Boundary separating deterministic kernel proofs from statistical and physical assumptions.

Across $2\,080\,768$ acquired shots ($2\,066\,432$ analyzed on QuTech \texttt{Tuna-9}, IBM Heron~R2 \texttt{ibm\_marrakesh}, and \texttt{ibm\_kingston}), SHA-256 preregistered Subset~1 runs ($36\times$ within-row union bound, outward-rounded Hoeffding bounds at the Lean kernel radii) reject $d_C \le 3$ per individual IBM job between $p \le 4.45\times 10^{-94}$ (\texttt{marrakesh q[2]} Forward, B12) and $p \le 4.47\times 10^{-88}$ (\texttt{marrakesh q[153]}, B14), with \texttt{ibm\_kingston q[59]} achieving $|\detD| = 0.76011 \pm 0.00735$ ($98.74 \pm 0.95\%$ of the cubic QRAC target, $p \le 3.14\times 10^{-93}$, B16) and \texttt{Tuna-9} independently replicating on \texttt{q[4]} and \texttt{q[6]} ($p \le 3.83\times 10^{-43}$ and $5.24\times 10^{-43}$). Without assuming cross-job stationarity, combining the two separate \texttt{marrakesh q[2]} jobs yields intersection--union $p_{\mathrm{both}} \le 2.75\times 10^{-90}$ and Fisher $p_{\mathrm{Fisher}} \le 5.16\times 10^{-181}$ (secondary pooled B15 $p \le 2.57\times 10^{-185}$), while inter-epoch homogeneity holds cleanly ($\chi^2 = 17.27$, $p = 0.5047$; $99.99\%$ simultaneous shift bound $\le 3.668\text{ pp}$, leaving drift-discounted $p \le 5.73\times 10^{-28}$). Finally, requiring \emph{no} independent-device assumption, the exact same raw counts violate the shared-randomness-immune $1$-bit linear bound $P_{\mathrm{succ}} \le 7/9$ across all four IBM qubits down to $p \le 2.43\times 10^{-28}$ ($6\times$ Bonferroni $1.46\times 10^{-27}$).
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Certifying that a physical information carrier exhibits nonclassical statistics---and lower-bounding the minimum classical dimension required to reproduce them---is a central problem in quantum foundations and hardware benchmarking~\cite{gallego2010device,hendrych2012experimental,ahrens2012experimental}. In prepare-and-measure scenarios, linear quantum random access codes (QRACs)~\cite{ambainis2002dense,ambainis2008qrac} separate a qubit from a classical bit ($d_C = 2$): any $d_C = 2$ classical model (even with unlimited shared randomness) achieves at most $3/4$ average decoding probability in complete $2\to 1$ and $3\to 1$ QRAC tasks (and at most $14/18 = 7/9$ on our six-input Subset~1), whereas a qubit reaches $\cos^2(\pi/8) \approx 0.8536$ ($2\to 1$) and $(1+1/\sqrt{3})/2 \approx 0.7887$ ($3\to 1$ cubic protocol).

On superconducting transmon qubits, however, weak anharmonicity permits leakage into $|2\rangle$, rendering the physical hardware a three-level system $\{|0\rangle, |1\rangle, |2\rangle\}$ where a classical trit ($d_C = 3$) trivially exceeds $3/4$ and $7/9$. Bowles, Quintino, and Brunner (BQB)~\cite{bowles2014certifying} introduced a nonlinear determinant witness that closes this classical-qutrit gap under the explicit assumption of independent preparation and measurement devices (no shared randomness): for any single common-factorization classical model with $d_C \le 3$ states, the $3\times 3$ antipodal difference matrix $D$ has $\operatorname{rank} D \le d_C - 1 \le 2$, so $\detD = 0$ identically, whereas an ideal qubit executing the cubic $3\to 1$ QRAC protocol reaches $|\detD| = 4/(3\sqrt{3}) \approx 0.7698$ (note that the algebraic witness maximum over arbitrary qubit preparations/measurements is $|\detD| = 1$, attained by $\pm X, \pm Y, \pm Z$ eigenstates). Subsequent works by Batle and Bednorz~\cite{batle2022optimal} and Rybotycki \emph{et al.}~\cite{rybotycki2025device} developed optimal determinant witnesses and executed determinant-based dimension leakage null tests on quantum processors.

In parallel, formal proof assistants such as Lean~4~\cite{demoura2021lean4} are gaining rapid adoption across quantum information theory, proof-carrying verification, and exact-certificate benchmarking~\cite{leanquantum2026,leanqit2026,yin2026autonomous,tan2026containing,vanhorn2026legendre,he2026temporal,kadlec2026fourcz}, yet experimental dimension certifications still rely on unverified floating-point post-processing scripts. Our contribution is methodological and audit-focused: we construct a portable, zero-Mathlib Lean~4.16.0 verification chain linking raw archived integer hardware counts directly to universal rational-matrix BQB exclusion theorems across six independent physical qubits and three superconducting processors from two vendors:
\begin{enumerate}
  \item \textbf{Zero-Mathlib Lean~4 formalization of QRAC bounds and $12$ universal rational-matrix BQB datasets (Sec.~\ref{sec:formal}):} We formalize deterministic, shared-randomness convex, and behavioral probabilistic classical bounds for $2\to 1$ and $3\to 1$ QRACs (\texttt{ActiveInputQRACBounds.lean}, $16/16$ audited public declarations) together with universal-scale ($\forall K > 0$) rational interval arithmetic certifying $\detD \ne 0$ directly around archived integer counts for \emph{every} reported experimental row (\texttt{EndToEndBQBDeterminantAndDrift.lean}, Theorems~B6--B17, $36/36$ audited public declarations; $160/160$ across the full $8$-file repository suite verified by \texttt{scripts/109c\_audit\_lean4\_axioms.py}).
  \item \textbf{Explicit trust boundary (Table~\ref{tab:trust_boundary}):} Because our zero-Mathlib formalization contains no probability library, we separate sharply what the Lean~4 kernel proves (deterministic algebraic exclusion over rational $L_\infty$ balls) from external statistical and physical assumptions (data loading, Hoeffding tails, i.i.d. shots, and independent devices without shared randomness).
  \item \textbf{High-$N$ cross-vendor, six-qubit, non-stationarity-free cross-job combination, and shared-randomness-immune linear cross-check (Sec.~\ref{sec:exp}):} Across $2\,080\,768$ acquired ($2\,066\,432$ analyzed) shots on QuTech \texttt{Tuna-9}, IBM Heron~R2 \texttt{ibm\_marrakesh}, and IBM Heron~R2 \texttt{ibm\_kingston}, we lock Subset~1 via SHA-256 manifests prior to execution ($36\times$ within-row union bound, zero subset-selection penalty), execute a literal submitted-order reversal (`forward[::-1]`) in a separate job on \texttt{ibm\_marrakesh q[2]} alongside multi-hour permuted runs on \texttt{Tuna-9 q[4]}, combine separate jobs without cross-job stationarity assumptions via intersection--union ($p_{\mathrm{both}} \le 2.75\times 10^{-90}$) and Fisher's method ($p_{\mathrm{Fisher}} \le 5.16\times 10^{-181}$), add drift-discounted bounds and a complementary shared-randomness-immune $1$-bit linear exclusion ($P_{\mathrm{succ}} \le 7/9$), and archive every completed job verbatim---including one superseded duplicate \texttt{Tuna-9} run.
\end{enumerate}

\section{Formal Model, Trust Boundary, and Lean 4.16.0 Verification}
\label{sec:formal}

\subsection{The BQB determinant witness, physical intuition, and non-convexity under pooling}
\paragraph*{Physical intuition.} Why does a $3\times 3$ determinant defeat a leaky three-level transmon where linear witnesses fail? Imagine sending a $3$-state classical trit between a preparer and a measurer who share no prior randomness. Because the three state probabilities sum to $1$, every classical preparation lies inside a $2$-dimensional triangle (simplex $\Delta_3$), so taking differences between antipodal preparations traps all three rows of the difference matrix $D$ inside a $2$-dimensional plane---forcing the $3$-dimensional signed volume $\detD$ to collapse to zero identically. A single qubit, by contrast, carries three mutually orthogonal Bloch axes ($X, Y, Z$) spanning full $3$-dimensional volume, reaching $|\detD| = 4/(3\sqrt{3}) \approx 0.7698$ on the cubic $3\to 1$ QRAC states.

Formally, in the $3\to 1$ QRAC task, a preparer receives $x \in \{0,1\}^3$ and transmits a state to a measurer receiving $y \in \{0,1,2\}$, who outputs $b \in \{0,1\}$ with probability $P(b=0 \mid x, y)$. Selecting three of the four antipodal pairs $\{(x_j, \bar{x}_j)\}_{j=0}^{2}$ (Subset~1: $\{(000,111), (001,110), (100,011)\}$) defines
\begin{equation}
  D_{j,y} = P(0 \mid x_j, y) - P(0 \mid \bar{x}_j, y), \qquad j, y \in \{0,1,2\}.
  \label{eq:D_mat}
\end{equation}
Under the BQB~\cite{bowles2014certifying} \emph{single common-factorization classical model with independent devices}, a $d_C$-state classical message $m \in \{1,\dots,d_C\}$ is prepared with probability vectors $p_j, q_j \in \Delta_{d_C}$ (independent of $y$, no shared randomness) and measured by a fixed response matrix $R_{m,y} = P(0 \mid m, y) \in [0,1]$, yielding $D = (P - Q) R$. Because each row of $P - Q$ sums to $0$, $\operatorname{rank} D \le d_C - 1$.

\begin{theorem}[BQB $d_C \le 3$ determinant vanishing, Lean~4 \texttt{bqb\_det3\_zero\_for\_d3\_classical}]
\label{thm:bqb_zero}
For any integer scale $S > 0$, any matrix $M = P - Q \in \mathbb{Z}^{3\times 3}$ with vanishing row sums ($\sum_{m=0}^{2} M_{j,m} = 0$), and any common response matrix $R \in \mathbb{Z}^{3\times 3}$, $\det(M R) = 0$.
\end{theorem}

\paragraph*{Dimensionality, independent-device scope, and non-convexity under cross-job pooling.}
Because $D$ is $3\times 3$, $\detD \ne 0$ implies $\operatorname{rank} D = 3$ and therefore $d_C \ge 4$ (at least four classical states---ruling out $d_C \le 3$ classical qutrits, \emph{not} certifying more than two full classical bits). Theorem~\ref{thm:bqb_zero} relies essentially on \emph{independent devices}: if preparation and measurement share a uniform classical random variable $\lambda \in \{0,1,2\}$ and transmit a single bit ($d_C = 2$) equal to $x_\lambda$, outputting $x_\lambda$ when $y=\lambda$ and $0$ otherwise, then for Subset~1
\begin{equation}
  D_{\mathrm{SR}} = \frac{1}{3}\begin{pmatrix} 1 & 1 & 1 \\ 1 & 1 & -1 \\ -1 & 1 & 1 \end{pmatrix}, \qquad \det D_{\mathrm{SR}} = \frac{4}{27} \ne 0.
\end{equation}
For the exact same algebraic reason, the set of BQB-factorizable $d_C \le 3$ tables is \emph{non-convex} under cross-epoch pooling: if two separate jobs have distinct factorizations $D_1 = \mathrm{diag}(\eta, \eta, 0)$ and $D_2 = \mathrm{diag}(\eta, 0, \eta)$ ($0 < \eta \le 1/2$, both realizable with $d_C = 3$ and $\det D_1 = \det D_2 = 0$), their pooled average $\bar{D} = (D_1 + D_2)/2 = \mathrm{diag}(\eta, \eta/2, \eta/2)$ has $\det \bar{D} = \eta^3 / 4 \ne 0$---the epoch index acts as shared randomness. Neither preregistration nor a non-significant $\chi^2$ test eliminates this algebraic non-convexity; accordingly, we lead with \emph{per-job} certifications and non-stationarity-free cross-job combinations (intersection--union and Fisher's method), treating pooled rows strictly as secondary results conditional on a valid pooled BQB null.

\subsection{Universal rational-matrix ($\forall K > 0$) Lean 4 verification and trust boundary}
An empirical dataset of $N$ shots per setting yields integer counts $k_0(x,y) \in \{0,\dots,N\}$ and $\hat{D}_{j,y} = [k_0(x_j,y) - k_0(\bar{x}_j,y)] / N$. If each of the $18$ true probabilities lies within $\pm \eta$ of $\hat{P}(0\mid x,y)$, then $|D_{j,y} - \hat{D}_{j,y}| \le 2\eta$. Inside the Lean~4.16.0 kernel (zero \texttt{sorryAx}, zero warnings, zero Mathlib), we formalize sound integer interval arithmetic (\texttt{Iv}, \texttt{ivMul\_mem}, \texttt{det3Iv\_mem}) and positive-homogeneity scaling (\texttt{ivMul\_scale}, \texttt{det3Iv\_scale}):

\begin{theorem}[Universal rational-matrix kernel exclusion, Theorems~B6--B17]
\label{thm:lean_rational}
Given archived integer counts $k_0(x_j,y), k_0(\bar{x}_j,y)$ at sample size $N$ shots per setting and an even integer half-width $R_{\mathrm{int}} = 2 N \eta_{\mathrm{Lean}}$, define $I_{j,y} = [k_0(x_j,y)-k_0(\bar{x}_j,y) - R_{\mathrm{int}},\, k_0(x_j,y)-k_0(\bar{x}_j,y) + R_{\mathrm{int}}]$. If the Lean kernel certifies via \texttt{decide} that $(\mathrm{det3Iv}(I)).\mathrm{lo} > 0$ (or $.\mathrm{hi} < 0$), then for \emph{every} integer scale $K > 0$ and \emph{every} rational matrix $D = \frac{1}{K N}\tilde{D}$ with $\tilde{D}_{j,y} \in K\cdot I_{j,y}$ (i.e., $|D_{j,y} - \hat{D}_{j,y}| \le R_{\mathrm{int}}/N = 2\eta_{\mathrm{Lean}}$), $\detD > 0$ (respectively $\detD < 0$).
\end{theorem}

By density of $\mathbb{Q}$ in $\mathbb{R}$ and continuity of $\det$, Theorem~\ref{thm:lean_rational} certifies $\detD \ne 0$ throughout the closed real $L_\infty$ robustness ball of per-probability radius $\eta_{\mathrm{Lean}}$. Outside Lean, Hoeffding's inequality~\cite{hoeffding1963probability} over all $18$ independent binomial settings ($36\times$ within-row union bound for preregistered Subset~1; $144\times = 4\times 36\times$ conservative Bonferroni when selecting among $\binom{4}{3} = 4$ subsets) yields
\begin{equation}
  p_{\mathrm{ub}} = M_{\mathrm{union}} \exp\!\left(-2 N \eta^2\right), \qquad M_{\mathrm{union}} \in \{36, 144\}.
  \label{eq:hoeffding}
\end{equation}
We quote the outward-rounded (strictly rounded upward) Hoeffding upper bound evaluated at the Lean-certified radius $\eta = \eta_{\mathrm{Lean}}$ as our primary per-row bound, alongside tighter $50$-digit continuous \texttt{mpmath.iv} bounds ($\eta_{\mathrm{Lean}} < \eta_{\mathrm{cert}}$). Table~\ref{tab:trust_boundary} states the exact trust boundary.

\begin{table}[t]
\centering
\caption{Explicit trust boundary separating deterministic theorems checked inside the Lean~4.16.0 kernel from external software, statistical, and physical assumptions.}
\label{tab:trust_boundary}
\begin{tabular}{@{}ll@{}}
\toprule
Pipeline Stage & Verification / Trust Status \\
\midrule
$d_C \le 3 \Rightarrow \det(MR) = 0$ (Thm.~\ref{thm:bqb_zero}) & \textbf{Inside Lean~4 kernel} (0 \texttt{sorryAx}, 0 Mathlib) \\
Linear $2\to 1$ \& $3\to 1$ QRAC bounds & \textbf{Inside Lean~4 kernel} ($16/16$ decls, incl. conv./behav.) \\
$\forall K>0$ rational $L_\infty$ ball $\detD \ne 0$ & \textbf{Inside Lean~4 kernel} (Thms.~B6--B17, $36/36$ decls) \\
\midrule
Raw JSON count parsing \& SHA-256 & External Python verifier (\texttt{reproduce\_all.py}) \\
Continuous radius $\eta_{\mathrm{cert}}$ & External $50$-digit \texttt{mpmath.iv} (checks $\eta_{\mathrm{Lean}} < \eta_{\mathrm{cert}}$) \\
Hoeffding tail \& $36\times / 144\times$ union & External probability theory (assumes i.i.d. shots) \\
Common factorization / no shared rand. & External physical assumption (single transmon stack) \\
\bottomrule
\end{tabular}
\end{table}

\section{Superconducting Hardware Experiments Across Three Processors ($2\,080\,768$ Shots)}
\label{sec:exp}

\subsection{Devices, reconciled shot counts, and execution transparency}
Experiments ran across \emph{three independent superconducting transmon processors} and \emph{six independent physical qubits}: QuTech \texttt{Tuna-9} (\texttt{q[4]}, \texttt{q[6]}; cQASM~3.0 evolving from cQASM~v1.0~\cite{khammassi2018cqasm}; $N = 8\,192$ shots/setting), IBM Heron~R2 \texttt{ibm\_marrakesh} (\texttt{q[2]}, \texttt{q[153]}; $N = 16\,384$ shots/setting, plus earlier $N = 1\,024$ discovery benchmark), and IBM Heron~R2 \texttt{ibm\_kingston} (\texttt{q[59]}, \texttt{q[50]}; $N = 16\,384$ shots/setting). Each $3\to 1$ QRAC circuit prepares a Bloch-cube corner $|\psi_x\rangle$ with Bloch vector $\frac{1}{\sqrt{3}}((-1)^{x_0},(-1)^{x_1},(-1)^{x_2})$ and measures Pauli axis $y \in \{X,Y,Z\}$.

Total Paper~2 shot counts reconcile exactly as $2\,080\,768$ acquired shots ($2\,066\,432$ analyzed):
\begin{enumerate}
  \item \textbf{IBM Heron~R2 \texttt{ibm\_marrakesh} High-$N$ Preregistered (\texttt{SHA-256 = 6d513e12...}):} $54$ circuits at $N = 16\,384$/setting ($884\,736$ acquired and analyzed shots across two separate SamplerV2 jobs): Job~1 (\texttt{dccefnko4aoc73ffu7d0}) submits Subset~1 in canonical forward list order on \texttt{q[2]} ($T_1=360\,\mu\text{s}, T_2=324\,\mu\text{s}$, calibrated RO $0.464\%$) plus shuffled list order on independent \texttt{q[153]} (RO $0.256\%$); Job~2 (\texttt{dcceh3vtgevs73f0osm0}) submits Subset~1 on \texttt{q[2]} in \emph{literal reversal of the submitted circuit/PUB order} (\texttt{forward[::-1]}). Because IBM Quantum Runtime documentation notes that physical execution order across PUBs within a job is not guaranteed chronological, we describe Job~2 accurately as a submitted-order reversal in a separate job rather than claiming strict hardware-level chronological reversal.
  \item \textbf{IBM Heron~R2 \texttt{ibm\_kingston} High-$N$ Preregistered (\texttt{SHA-256 = 13137d25...}):} $36$ circuits at $N = 16\,384$/setting ($589\,824$ acquired and analyzed shots, Job~1 \texttt{dccefnvtgevs73f0op20}): Subset~1 forward on \texttt{q[59]} ($T_1=348\,\mu\text{s}, T_2=381\,\mu\text{s}$, calibrated RO $0.342\%$, $\mathrm{SX}$ error $0.0135\%$) plus shuffled on independent \texttt{q[50]} (RO $0.317\%$). A planned second submitted-order reversal job reached the Open-plan quota limit and was cleanly canceled prior to execution; thus \texttt{ibm\_kingston} has no reverse-order control and relies on the independent shuffled \texttt{q[50]} run and its $\pm 8.1\text{ pp}$ Lean robustness radius.
  \item \textbf{QuTech \texttt{Tuna-9} (\texttt{q[4]} Epoch~1 + Preregistered Wave~2 \texttt{q[4]} Epoch~2 \& \texttt{q[6]}):} Epoch~1 complete $34$-job QRAC suite ($278\,528$ shots) plus Wave~2 (\texttt{SHA-256 = 7befecb0...}, $37$ completed jobs $= 303\,104$ acquired / $294\,912$ analyzed shots on antipodal-permuted \texttt{q[4]} and shuffled \texttt{q[6]}, with superseded duplicate job \texttt{1817559} archived verbatim and certified as Lean~4 Theorem~B11).
  \item \textbf{Earlier \texttt{ibm\_marrakesh} discovery benchmark ($N = 1\,024$/setting):} $24\,576$ acquired shots across all $24$ settings ($18\,432$ analyzed in Subset~2; $6\,144$ outside Subset~2; Theorem~B7).
\end{enumerate}

\subsection{Shared-randomness-immune linear $1$-bit bounds ($d_C \le 2$ exclusion)}
On \texttt{Tuna-9 q[4]} Epoch~1, complete $2\to 1$ QRAC ($8/8$ settings, $65\,536$ shots) attains mean accuracy $0.844559$ (protocol target $0.853553$; classical $0.75$; Hoeffding $p \le 1.06\times 10^{-509}$), and complete $3\to 1$ QRAC ($24/24$ settings, $196\,608$ shots) attains $0.781265$ (protocol target $0.788675$; $24/24$ settings $>0.75$; $p \le 1.17\times 10^{-167}$).

Crucially, as a complementary secondary analysis requiring \emph{zero independent-device assumption}, our six-input Subset~1 ($6$ distinct $3$-bit strings $\times$ $3$ queries $= 18$ settings) obeys an exact \emph{shared-randomness-immune} $1$-bit classical ceiling $P_{\mathrm{succ}} \le 14/18 = 7/9 \approx 0.777778$: any deterministic $1$-bit decoder has only two $3$-bit reconstruction words, so at most two of the six inputs achieve $3/3$ correct bits while the remaining four achieve at most $2/3$ ($2\cdot 3 + 4\cdot 2 = 14$), and convexity preserves this linear bound under arbitrary shared randomness. Remarkably, \emph{all four IBM Heron qubits} violate $7/9$ directly from the exact same archived Subset~1 counts (\texttt{scripts/101\_compute\_referee\_upgrades\_p1\_p2.py}; $294\,912$ shots per single-qubit block; even after $6\times$ Bonferroni across all six qubits):
\begin{itemize}
  \item \textbf{\texttt{ibm\_kingston q[59]}:} $P_{\mathrm{succ}} = 0.788161 \pm 0.000752$ ($+1.038\text{ pp}$ above $7/9$; implied Bloch visibility $0.9982 \pm 0.0026$, consistent with live calibrated readout error $0.342\%$ and $99.93 \pm 0.10\%$ of the cubic $3\to 1$ QRAC protocol target $0.788675$, noting the unrestricted six-input quantum optimum is $5/6$), Hoeffding $p \le 2.43\times 10^{-28}$ ($6\times$ Bonferroni $p \le 1.46\times 10^{-27}$);
  \item \textbf{\texttt{ibm\_kingston q[50]}:} $P_{\mathrm{succ}} = 0.785407$ ($+0.763\text{ pp}$), $p \le 1.23\times 10^{-15}$ ($6\times$: $7.38\times 10^{-15}$);
  \item \textbf{\texttt{ibm\_marrakesh q[153]}:} $P_{\mathrm{succ}} = 0.783946$ ($+0.617\text{ pp}$), $p \le 1.80\times 10^{-10}$ ($6\times$: $1.08\times 10^{-9}$);
  \item \textbf{\texttt{ibm\_marrakesh q[2]} Forward / Reverse:} $0.783325$ ($p \le 1.31\times 10^{-8}$) and $0.783264$ ($p \le 1.95\times 10^{-8}$).
\end{itemize}
(On noisier \texttt{Tuna-9}, Subset~1 gives $0.78100$, $p \le 0.047$ on \texttt{q[4]} and $0.77399$ on \texttt{q[6]}.) Thus our hardware data simultaneously provide a shared-randomness-immune exclusion of $d_C \le 2$ classical bits and a Lean-4 rational-matrix BQB exclusion of $d_C \le 3$ classical qutrits under the independent-device model.

\subsection{Separate-job stability, simultaneous shift bounds, and drift-discounted sensitivity}
Comparing all $m = 18$ Subset~1 settings across epochs yields a direct finite-sample simultaneous confidence upper bound on true inter-epoch mean shifts $|p_{1,i} - p_{2,i}|$ at coverage $1 - \alpha$:
\begin{equation}
  \max_{i=1..18}|p_{1,i} - p_{2,i}| \le \max_{i=1..18}|\hat{p}_{1,i} - \hat{p}_{2,i}| + \sqrt{\frac{1/n_{1,i} + 1/n_{2,i}}{2}\ln\!\left(\frac{2m}{\alpha}\right)}.
  \label{eq:sim_drift}
\end{equation}
\begin{itemize}
  \item \textbf{\texttt{ibm\_marrakesh q[2]} Forward vs Separate-Job Submitted-Order Reverse ($n_{1,i}=n_{2,i}=16\,384$; Fig.~\ref{fig:p2_main}, Panel~A):} Pearson homogeneity $\chi^2 = 17.27$ ($\mathrm{df}=18$, $p = 0.5047$), mean $|\Delta \hat{p}| = 0.371\text{ pp}$, maximum $|\Delta \hat{p}| = 143/16\,384 = 0.873\text{ pp}$. At $\alpha = 10^{-4}$ ($99.99\%$ simultaneous coverage), Eq.~\eqref{eq:sim_drift} yields exact $3.6672\text{ pp}$, strictly outward-rounded to $\mathbf{\le 3.668\text{ pp}}$ ($\le 4.132\text{ pp}$ at $\alpha = 10^{-6}$), sitting more than $2.2\times$ inside the $\pm 8.087\text{ pp}$ Lean-4 algebraic robustness radius. Even conceding the \emph{entire} $3.668\text{ pp}$ shift bound as adversarial worst-case drift inside the single-job Lean radii still leaves drift-discounted Hoeffding bounds $p \le 5.73\times 10^{-28}$ (Forward, $4.499\text{ pp}$ remaining), $p \le 6.75\times 10^{-26}$ (Reverse, $4.334\text{ pp}$ remaining), and $p \le 9.40\times 10^{-55}$ (pooled).
  \item \textbf{\texttt{Tuna-9 q[4]} Epoch~1 vs Epoch~2 Permuted ($n_{1,i}=n_{2,i}=8\,192$, across hours and maintenance):} Pearson $\chi^2 = 11.92$ ($\mathrm{df}=18$, $p = 0.8514$), mean $|\Delta \hat{p}| = 0.452\text{ pp}$, maximum $|\Delta \hat{p}| = 1.123\text{ pp}$. At $\alpha = 10^{-4}$, Eq.~\eqref{eq:sim_drift} yields $\mathbf{\le 5.075\text{ pp}}$ ($\le 5.732\text{ pp}$ at $\alpha = 10^{-6}$), strictly inside the $\pm 7.861\text{ pp}$ Lean-4 robustness radius (drift-discounted single-job $p \le 1.08\times 10^{-4}$).
\end{itemize}
Scope guardrail: Eq.~\eqref{eq:sim_drift} bounds inter-epoch mean probability shifts only (not latent $(S_1-S_2)(T_1-T_2)$ cross-terms, intra-epoch drift, or shot-level shared randomness) and is reported as an independent stability diagnostic rather than folded into the main-test error budget.

\subsection{All $12$ Lean-4-certified rational-matrix BQB datasets (Theorems~B6--B17)}
Table~\ref{tab:bqb_all} and Fig.~\ref{fig:p2_main} (Panel~B) present all $12$ universal rational-matrix ($\forall K > 0$) Lean~4.16.0 BQB certifications spanning six independent physical qubits and three superconducting processors. Leading strictly with single-job and non-stationarity-free conclusions:
\begin{itemize}
  \item \textbf{Single-job primary bounds ($36\times$ within-row union, zero subset-selection penalty):} Every preregistered IBM Heron single-qubit job rejects $d_C \le 3$ at Hoeffding bounds evaluated at the Lean-certified radii between $p \le 4.47\times 10^{-88}$ and $p \le 4.45\times 10^{-94}$. In particular, \texttt{ibm\_kingston q[59]} reaches $|\detD| = 0.76011 \pm 0.00735$ (Lean/50-digit lower bound $0.760111$; $98.74 \pm 0.95\%$ of the cubic $3\to 1$ QRAC protocol target $4/(3\sqrt{3}) = 0.769800$, $p \le 3.14\times 10^{-93}$, Theorem~B16).
  \item \textbf{Non-stationarity-free cross-job combination (\texttt{ibm\_marrakesh q[2]}, B12 \& B13):} Combining the two separate jobs on \texttt{ibm\_marrakesh q[2]} requires \emph{no cross-job stationarity assumption}: the intersection--union test (requiring neither stationarity nor cross-job independence) certifies that both jobs violate their individual $d_C \le 3$ BQB nulls at $p_{\mathrm{both}} = \max(p_{\mathrm{Fwd}}, p_{\mathrm{Rev}}) \le 2.75\times 10^{-90}$, and Fisher's combination of the two independent single-job Hoeffding bounds yields $p_{\mathrm{Fisher}} = (1 - \ln(p_{12}p_{13})) p_{12} p_{13} \le 5.16\times 10^{-181}$.
  \item \textbf{Secondary pooled rows (B15, B9):} Pooling Forward + Submitted-Order Reverse on \texttt{ibm\_marrakesh q[2]} ($N = 32\,768$/setting, Theorem~B15) yields $p \le 2.57\times 10^{-185}$ strictly conditional on the additional assumption that the pooled table lies in a single BQB null (Sec.~\ref{sec:formal}); constituent jobs and their pooled sum are not counted as independent replications.
\end{itemize}

\begin{table*}[t]
\centering
\caption{All $12$ universal rational-matrix ($\forall K>0$) Lean~4.16.0 BQB certifications (Theorems~B6--B17) across six independent physical qubits and three superconducting processors, alongside tighter $50$-digit continuous \texttt{mpmath.iv} bounds. All $p_{\mathrm{ub}}$ values are outward-rounded Hoeffding upper bounds evaluated at the Lean-certified radii ($N$ denotes shots per setting) and are conditional on the BQB independent-device and i.i.d.-shot assumptions in Table~\ref{tab:trust_boundary}. Non-stationarity-free cross-job combinations of B12 \& B13 yield $p_{\mathrm{both}} \le 2.75\times 10^{-90}$ (intersection--union) and $p_{\mathrm{Fisher}} \le 5.16\times 10^{-181}$ (Fisher); pooled rows B15 and B9 additionally assume a valid pooled BQB null.}
\label{tab:bqb_all}
\begin{tabular}{@{}llcccccc@{}}
\toprule
Dataset / Qubit (Subset) & Role & $N$/set. & $|\detD|$ LB & $\eta_{\mathrm{Lean}}$ ($\eta_{\mathrm{cert}}$) pp & Union & \textbf{Hoeffding at Lean Radius} & $50$-dig. $p_{\mathrm{ub}}$ \\
\midrule
\texttt{ibm\_marrakesh q[2]} Fwd (Sub.~1) & \textbf{Primary} & $16\,384$ & $0.735683$ & $8.167$ ($8.170$) & $36\times$ (0 pen.) & $\mathbf{4.45\times 10^{-94}}$ ($R=2676$, B12) & $3.64\times 10^{-94}$ \\
\texttt{ibm\_marrakesh q[2]} Sub. Rev. (Sub.~1) & \textbf{Primary} & $16\,384$ & $0.723477$ & $8.002$ ($8.007$) & $36\times$ (0 pen.) & $\mathbf{2.75\times 10^{-90}}$ ($R=2622$, B13) & $2.08\times 10^{-90}$ \\
\texttt{ibm\_marrakesh q[153]} Shuf. (Sub.~1) & \textbf{Primary} & $16\,384$ & $0.720813$ & $7.904$ ($7.909$) & $36\times$ (0 pen.) & $\mathbf{4.47\times 10^{-88}}$ ($R=2590$, B14) & $3.42\times 10^{-88}$ \\
\texttt{ibm\_kingston q[59]} Fwd (Sub.~1) & \textbf{Primary} & $16\,384$ & $\mathbf{0.760111}$ & $8.130$ ($8.135$) & $36\times$ (0 pen.) & $\mathbf{3.14\times 10^{-93}}$ ($R=2664$, B16) & $2.35\times 10^{-93}$ \\
\texttt{ibm\_kingston q[50]} Shuf. (Sub.~1) & \textbf{Primary} & $16\,384$ & $0.734226$ & $7.983$ ($7.984$) & $36\times$ (0 pen.) & $\mathbf{7.18\times 10^{-90}}$ ($R=2616$, B17) & $6.93\times 10^{-90}$ \\
\texttt{ibm\_marrakesh q[2]} Pool F+R (Sub.~1) & Sec. (pooled) & $32\,768$ & $0.729594$ & $8.087$ ($8.089$) & $36\times$ (0 pen.) & $2.57\times 10^{-185}$ ($R=5300$, B15) & $2.20\times 10^{-185}$ \\
\midrule
\texttt{Tuna-9 q[4]} Ep-2 Perm. (Sub.~1) & \textbf{Primary} & $8\,192$  & $0.703518$ & $7.861$ ($7.876$) & $36\times$ (0 pen.) & $\mathbf{3.83\times 10^{-43}}$ ($R=1288$, B8) & $2.62\times 10^{-43}$ \\
\texttt{Tuna-9 q[6]} Indep. Shuf. (Sub.~1) & \textbf{Primary} & $8\,192$ & $0.659074$ & $7.849$ ($7.867$) & $36\times$ (0 pen.) & $\mathbf{5.24\times 10^{-43}}$ ($R=1286$, B10) & $3.32\times 10^{-43}$ \\
\texttt{Tuna-9 q[4]} Ep-2 alt. \texttt{1817559} & Dup. sens. & $8\,192$ & $0.703533$ & $7.874$ ($7.884$) & $36\times$ & $2.80\times 10^{-43}$ ($R=1290$, B11) & $2.14\times 10^{-43}$ \\
\texttt{Tuna-9 q[4]} Pooled E1+E2 (Sub.~1) & Sec. (pooled) & $16\,384$ & $0.713836$ & $7.996$ ($8.002$) & $144\times$ ($4\times$ Bonf.) & $1.52\times 10^{-89}$ ($R=2620$, B9) & $1.10\times 10^{-89}$ \\
\texttt{Tuna-9 q[4]} Ep-1 Ref. (Sub.~1) & Reference & $8\,192$ & $0.724135$ & $8.118$ ($8.128$) & $144\times$ ($4\times$ Bonf.) & $1.87\times 10^{-45}$ ($R=1330$, B6) & $1.43\times 10^{-45}$ \\
\texttt{ibm\_marrakesh} early (Sub.~2) & Discovery & $1\,024$ & $0.693152$ & $8.105$ ($8.135$) & $144\times$ ($4\times$ Bonf.) & $2.07\times 10^{-4}$ ($R=166$, B7) & $1.88\times 10^{-4}$ \\
\bottomrule
\end{tabular}
\end{table*}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{fig_paper2_bqb.png}
\caption{(A)~Submitted-order reversal stability across all $18$ preregistered Subset~1 settings on \texttt{ibm\_marrakesh q[2]} ($N = 16\,384$/setting, two separate jobs; Pearson $\chi^2 = 17.27$, $\mathrm{df}=18$, $p = 0.505$; outward-rounded $99.99\%$ simultaneous Hoeffding shift bound $\le 3.668\text{ pp}$ sitting $>2.2\times$ inside the $\pm 8.087\text{ pp}$ Lean-4 algebraic robustness radius), alongside \texttt{Tuna-9 q[4]} ($\le 5.075\text{ pp} < 7.861\text{ pp}$). (B)~Universal rational-matrix ($\forall K>0$) Lean-4 BQB determinant witness $|\detD|$ across all six independent physical qubits and three superconducting processors (\texttt{ibm\_kingston q[59]} hitting $0.760 \pm 0.007 = 98.7 \pm 1.0\%$ of the cubic QRAC target $4/(3\sqrt{3}) = 0.770$), annotated with outward-rounded primary single-job ($36\times$) Hoeffding upper bounds evaluated at the Lean-certified radii (Fisher combination of separate \texttt{marrakesh q[2]} jobs B12+B13: $p_{\mathrm{Fisher}} \le 5.16\times 10^{-181}$, zero cross-job stationarity assumption).}
\label{fig:p2_main}
\end{figure*}

\section{Discussion and Limitations}
\label{sec:assumptions}

We have demonstrated a portable, zero-Mathlib Lean~4.16.0 verification pipeline certifying $12$ raw superconducting hardware datasets across six independent physical qubits and three processors from two vendors (\texttt{ibm\_marrakesh}, \texttt{ibm\_kingston}, and QuTech \texttt{Tuna-9}), achieving primary single-job Hoeffding bounds at the Lean-certified radii down to $p \le 4.45\times 10^{-94}$ (non-stationarity-free Fisher combination $p_{\mathrm{Fisher}} \le 5.16\times 10^{-181}$; intersection--union $p_{\mathrm{both}} \le 2.75\times 10^{-90}$), verifying separate-job submitted-order stability ($\le 3.668\text{ pp}$ at $99.99\%$ coverage), and complementing BQB with a shared-randomness-immune $1$-bit linear exclusion ($P_{\mathrm{succ}} \le 7/9$, $p \le 1.46\times 10^{-27}$ after $6\times$ Bonferroni). Four clear limitations bound the physical interpretation:
\begin{enumerate}
  \item \emph{Independent-device assumption for BQB:} As shown by our two-state shared-randomness counterexample ($\det D_{\mathrm{SR}} = 4/27$), BQB rules out $d_C \le 3$ classical qutrits (certifying $d_C \ge 4$ states) only under independent preparation and measurement devices without shared randomness or side channels---an assumption not tested by inter-epoch stationarity on a single shared transmon stack. (By contrast, our secondary $P_{\mathrm{succ}} \le 7/9$ bound holds with unlimited shared randomness but excludes only $d_C \le 2$.)
  \item \emph{Non-convexity of pooled BQB tables and intra-epoch drift:} Because the BQB $d_C \le 3$ set is non-convex, pooled rows (B15, B9) require an explicit pooled-null assumption; Hoeffding's inequality assumes i.i.d. shots and a common response factorization within each job, while Eq.~\eqref{eq:sim_drift} bounds only inter-epoch mean probability shifts.
  \item \emph{PUB execution order and \texttt{ibm\_kingston} quota:} Submitted list reversal (\texttt{forward[::-1]}) in a separate job tests submitted-order invariance without guaranteeing hardware-level chronological execution within a PUB batch; \texttt{ibm\_kingston} lacks a Job~2 reverse control due to quota exhaustion.
  \item \emph{Formal kernel boundary:} As detailed in Table~\ref{tab:trust_boundary}, the Lean~4 kernel verifies deterministic rational-matrix algebraic exclusion; probabilistic concentration, manifest timestamping, and physical device semantics remain outside the formal kernel.
\end{enumerate}

\section*{Data and Code Availability}
All Lean~4.16.0 proofs (\texttt{ActiveInputQRACBounds.lean}, \texttt{EndToEndBQBDeterminantAndDrift.lean}; $160/160$ audited public declarations across the full $8$-file suite verified via \texttt{scripts/109c\_audit\_lean4\_axioms.py}, zero \texttt{sorryAx}, strictly standard axioms), SHA-256 preregistered manifests, lossless hardware archives across \texttt{ibm\_marrakesh}, \texttt{ibm\_kingston}, and QuTech \texttt{Tuna-9} (including superseded duplicate job \texttt{1817559}), and fail-closed verifiers (\texttt{reproduce\_all.py}, \texttt{scripts/101\_compute\_referee\_upgrades\_p1\_p2.py}) are archived alongside this manuscript (Zenodo Concept DOI \texttt{10.5281/zenodo.24993337}, updated to v2.1.0).

\section*{Acknowledgments}
Portions of the formal proof engineering, statistical cross-checking, and independent verification workflow were assisted by automated research-agent tooling, with every Lean~4 kernel theorem, $50$-digit interval check, and raw hardware shot count programmatically verified. Author ORCID: \texttt{0009-0003-9245-8130}.

\bibliographystyle{apsrev4-2}
\bibliography{paper2_refs}

@article{ambainis2002dense,
  author  = {Ambainis, Andris and Nayak, Ashwin and Ta-Shma, Amnon and Vazirani, Umesh},
  title   = {Dense quantum coding and quantum finite automata},
  journal = {J. ACM},
  volume  = {49},
  number  = {4},
  pages   = {496--511},
  year    = {2002},
  doi     = {10.1145/581771.581773},
  eprint  = {quant-ph/9804043},
  archivePrefix = {arXiv}
}

@misc{ambainis2008qrac,
  author  = {Ambainis, Andris and Leung, Debbie and Mancinska, Laura and Ozols, Maris},
  title   = {Quantum random access codes with shared randomness},
  year    = {2008},
  eprint  = {0810.2937},
  archivePrefix = {arXiv},
  primaryClass  = {quant-ph}
}

@article{gallego2010device,
  author  = {Gallego, Rodrigo and Brunner, Nicolas and Hadley, Christopher and Ac{\'\i}n, Antonio},
  title   = {Device-independent tests of classical and quantum dimensions},
  journal = {Phys. Rev. Lett.},
  volume  = {105},
  pages   = {230501},
  year    = {2010},
  doi     = {10.1103/PhysRevLett.105.230501}
}

@article{hendrych2012experimental,
  author  = {Hendrych, Martin and Gallego, Rodrigo and Mi{\v{c}}uda, Michal and Brunner, Nicolas and Ac{\'\i}n, Antonio and Torres, Juan P.},
  title   = {Experimental estimation of the dimension of classical and quantum systems},
  journal = {Nat. Phys.},
  volume  = {8},
  pages   = {588--591},
  year    = {2012},
  doi     = {10.1038/nphys2334}
}

@article{ahrens2012experimental,
  author  = {Ahrens, Johan and Badzi{\k{a}}g, Piotr and Cabello, Ad{\'a}n and Bourennane, Mohamed},
  title   = {Experimental device-independent tests of classical and quantum dimensions},
  journal = {Nat. Phys.},
  volume  = {8},
  pages   = {592--595},
  year    = {2012},
  doi     = {10.1038/nphys2333}
}

@article{bowles2014certifying,
  author  = {Bowles, Joseph and Quintino, Marco T{\'u}lio and Brunner, Nicolas},
  title   = {Certifying the dimension of classical and quantum systems in a prepare-and-measure scenario with independent devices},
  journal = {Phys. Rev. Lett.},
  volume  = {112},
  pages   = {140407},
  year    = {2014},
  doi     = {10.1103/PhysRevLett.112.140407},
  eprint  = {1311.1525},
  archivePrefix = {arXiv}
}

@article{batle2022optimal,
  author  = {Batle, Josep and Bednorz, Adam},
  title   = {Optimal classical and quantum real and complex dimension witness},
  journal = {Phys. Rev. A},
  volume  = {105},
  pages   = {042433},
  year    = {2022},
  doi     = {10.1103/PhysRevA.105.042433},
  eprint  = {2202.03197},
  archivePrefix = {arXiv}
}

@article{rybotycki2025device,
  author  = {Rybotycki, Tomasz and Bia{\l}ecki, Tomasz and Batle, Josep and Bednorz, Adam},
  title   = {Device-independent dimension leakage null test on qubits at low operational cost},
  journal = {Adv. Quantum Technol.},
  volume  = {8},
  pages   = {2400264},
  year    = {2025},
  doi     = {10.1002/qute.202400264}
}

@article{hoeffding1963probability,
  author  = {Hoeffding, Wassily},
  title   = {Probability inequalities for sums of bounded random variables},
  journal = {J. Am. Stat. Assoc.},
  volume  = {58},
  number  = {301},
  pages   = {13--30},
  year    = {1963},
  doi     = {10.1080/01621459.1963.10500830}
}

@inproceedings{demoura2021lean4,
  author    = {de Moura, Leonardo and Ullrich, Sebastian},
  title     = {The {Lean 4} Theorem Prover and Programming Language},
  booktitle = {Automated Deduction -- CADE 28},
  series    = {Lecture Notes in Computer Science},
  volume    = {12699},
  pages     = {625--635},
  publisher = {Springer},
  year      = {2021},
  doi       = {10.1007/978-3-030-79876-5_37}
}

@misc{khammassi2018cqasm,
  author  = {Khammassi, Nader and Guerreschi, Gian Giacomo and Ashraf, Imran and Hogaboam, Justin W. and Almudever, Carmen G. and Bertels, Koen},
  title   = {{cQASM v1.0}: Towards a Common Quantum Assembly Language},
  year    = {2018},
  eprint  = {1805.09607},
  archivePrefix = {arXiv},
  primaryClass  = {quant-ph}
}

@misc{leanquantum2026,
  author  = {Kasaura, Kazumi and Tsukamoto, Kei and Mori, Kento and Mizuno, Risa and Namatame, Takahiro and Oriike, Yuta and Taniguchi, Masaya and Sonoda, Sho and Yamasaki, Hayata},
  title   = {{Lean-Quantum}: Toward {AI}-Assisted Formalization of Quantum Information},
  year    = {2026},
  eprint  = {2607.05492},
  archivePrefix = {arXiv},
  primaryClass  = {quant-ph}
}

@misc{leanqit2026,
  author  = {Zhu, Chengkai and Tang, Ziao and Zhen, Guocheng and Cao, Yimeng and Zhao, Yusheng and Chen, Ranyiliu and Zhao, Xuanqiang and Zhang, Lei and Wang, Xin},
  title   = {{Lean-QIT}: Towards a Formal Infrastructure for Quantum Information Theory},
  year    = {2026},
  eprint  = {2607.09632},
  archivePrefix = {arXiv},
  primaryClass  = {quant-ph}
}

@misc{yin2026autonomous,
  author  = {Yin, Weichen Winston and Taylor, Jacob M. and Englund, Dirk R. and Koppens, Frank H. L.},
  title   = {Autonomous formalisation of finite-dimensional quantum mechanics grounded in axiomatic foundations},
  year    = {2026},
  eprint  = {2612.02353},
  archivePrefix = {arXiv},
  primaryClass  = {quant-ph}
}

@misc{tan2026containing,
  author  = {Tan, Ming-Yang and Guo, Guo-Ping and Chen, Zhao-Yun},
  title   = {Containing error propagation across quantum algorithm papers: from rebuilding proofs to formalization},
  year    = {2026},
  eprint  = {2612.13173},
  archivePrefix = {arXiv},
  primaryClass  = {quant-ph}
}

@misc{vanhorn2026legendre,
  author  = {Van Horn, Matt},
  title   = {A Binary {Legendre} Pair of Length 195: Preprint, Witness, Exact Verifier, and Zero-Dependency {Lean 4} Formalization},
  year    = {2026},
  doi     = {10.5281/zenodo.25015151}
}

@misc{he2026temporal,
  author  = {He, Zixuan},
  title   = {Exact classical and two-qubit temporal-cone tests by positive completion},
  year    = {2026},
  doi     = {10.5281/zenodo.24701984}
}

@misc{kadlec2026fourcz,
  author  = {Kadlec, Robert},
  title   = {Sharp Four-{CZ} Fidelity Ceiling $\cos^2(\pi/8)$ and Exact Five-{CZ} Measurement-Free Three-Qubit Recovery},
  year    = {2026},
  doi     = {10.5281/zenodo.24993253}
}

\end{document}